\documentclass[11pt]{article}
\usepackage[paperwidth=6.95in,paperheight=9.5in,left=.72in,right=.72in,top=.82in,bottom=.78in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools,newpxtext,newpxmath}
\usepackage[scaled=.94]{helvet}
\usepackage{microtype,graphicx,booktabs,tikz,eso-pic}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172D40}
\definecolor{navy}{HTML}{294662}
\definecolor{teal}{HTML}{056F68}
\definecolor{light}{HTML}{E8F3EF}
\definecolor{orange}{HTML}{BB4B26}
\definecolor{grey}{HTML}{496373}
\definecolor{fog}{HTML}{D3E2E4}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,pdfauthor={Yan Ru Pei},pdftitle={The cost of cancellation in tensor crossings},pdfsubject={A sharp rank tradeoff from commuting swaps},bookmarksopen=true}
\AddToShipoutPictureBG{\AtPageLowerLeft{\includegraphics[page=\thepage,width=\paperwidth,height=\paperheight]{crossing-folios.pdf}}}
\newcommand{\hf}[1]{\textsf{\bfseries\color{teal}#1}}
\newcommand{\pg}[2]{\clearpage\pdfbookmark[1]{#1. #2}{s#1}\hypertarget{sec#1}{}{\sffamily\bfseries\fontsize{19.7}{23}\selectfont{\color{teal}#1}\quad #2\par}\vspace{2pt}}
\newcommand{\topic}[1]{\par\vspace{2pt}{\sffamily\bfseries\fontsize{12}{14}\selectfont\color{teal}#1\par}\nopagebreak\vspace{-3pt}}
\newcommand{\foot}[1]{\par\vfill{\sffamily\fontsize{8.65}{10.9}\selectfont\color{grey}#1\par}}
\newcommand{\panel}[1]{\par\begingroup\setlength{\fboxsep}{9pt}\colorbox{light}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep}#1\end{minipage}}\endgroup\par}
\newcommand{\fig}[1]{\par\begingroup\centering#1\par\endgroup}
\newcommand{\captn}[1]{\par{\sffamily\small\color{grey}#1\par}}
\newcommand{\cf}[1]{\hyperlink{sec#1}{\S#1}}
\newcommand{\N}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\G}{\Gamma}

\newcommand{\E}{\mathbb E}
\newcommand{\bit}{\mathbb F_2}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\wt}{wt}
\newcommand{\kc}{\kappa_0}
\newcommand{\kcap}{\tfrac14\log_2(8/5)}
\newcommand{\Y}{\delta_{ik}\delta_{j\ell}}
\newcommand{\refp}[1]{\hyperlink{bib-#1}{\textcolor{teal}{[#1]}}}
\tikzset{wire/.style={line width=1.65pt,teal,line cap=round},other/.style={wire,orange},lab/.style={font=\sffamily\small,text=grey},arr/.style={-{Stealth[length=2mm]},thick,grey},site/.style={circle,fill=ink,inner sep=1.9pt}}
\begin{document}
\color{ink}\fontsize{10.8pt}{13.5pt}\selectfont
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}
\pdfbookmark[1]{The cost of cancellation in tensor crossings}{title}
{\sffamily\bfseries\fontsize{24.2}{27}\selectfont The cost of cancellation\\in tensor crossings\par}
\vspace{2pt}
{\sffamily\fontsize{13.2}{16}\selectfont\color{teal}A sharp rank tradeoff from commuting swaps\par}
\vspace{3pt}
{\sffamily\bfseries Yan Ru Pei\hspace{1em}\normalfont\sffamily\color{grey}18 December 2026\quad $\cdot$\quad Revised 26 December 2026\par}
\vspace{6pt}
\hf{Abstract.} Consider two identity wires, each with $d=2^n$ labels. We express their crossing as a sum of two arrays, each of matrix rank at most $R$ on a different cut. We charge cancellation by the sum of their Frobenius norms divided by the norm of their sum. With budget $K$, the optimal width is of order $d^2/K^2$ uniformly for $1\le K\le (8/5)^{n/4}$. The lower bound tolerates any fixed relative error below one. The upper bound is exact, with integer entries. Its proof combines commuting swaps selected by a binary linear map. This finite tradeoff uses only linear algebra.

\panel{\hf{Main theorem.} Let $R_\epsilon(n,K)$ denote the least width at relative error at most $\epsilon$ in \cf{1}. For $0\le\epsilon<1$ and $K$ in the range above,
\[
 (1-\epsilon^2)\frac{4^n}{K^2}
 \ \le\ R_\epsilon(n,K)\ \le\ R_0(n,K)\ \le\ 8\frac{4^n}{K^2}.
\]
In particular for $K=2^{\kappa n}$ the log width per bit tends to $2-2\kappa$ on $0\le\kappa\le\kc=\kcap\approx 0.16952$.}

\topic{What drives the saving?}
In the construction of Labib \refp{La} and Labib and Russo \refp{LR}, $M$ signed partial swaps sum to a multiple of a projector of rank at most $4^n/M$. On the other cut each swapped bit reduces rank by a factor of four. We compute the two summand norms and use the budget $K$ to choose $M$.

Doubling the budget cuts the predicted width by a factor of four, up to absolute constants in this range. This is a representation bound, with no running time guarantee.
\topic{Scope}
Sections 1--3 prove the theorem. Sections 4--8 extend the question to weighted wires and pure quantum states. The unrestricted geometric bounds are conditional on \refp{G} and \refp{A}. Sections 9--11 give a random-bond Ising example in which the ordering of two costs reverses with temperature.
\foot{Author-posted working paper. OpenAI Codex developed the argument, drafted the text and ran the finite checks at my direction. Separate AI reviewers checked the arguments and related work. This paper has not been peer reviewed. The \href{https://peabrane.github.io/files/pei-2026-arithmetic-tensor-geometry.pdf}{companion lecture notes} introduce the index notation.}

\pg{1}{Two cuts and one norm budget}
The indices $i,j,k,\ell$ range over $d=2^n$ binary strings. Set $N=d^2$. We want
\[
 Y_{ijk\ell}=\Y\ \simeq\
 \underbrace{U_{ija}V_{ak\ell}}_{P_{ijk\ell}}
 +\underbrace{L_{i\ell b}M_{bjk}}_{Q_{ijk\ell}}=X_{ijk\ell}.
\]
Sum over $a$ and $b$ only, each with at most $R$ values. Equivalently $P$ and $Q$ have rank at most $R$ on $ij\mid k\ell$ and $i\ell\mid kj$, respectively.

\fig{\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \dx/\id/\labl in {0/0/{identity},4.65/1/{first cut},9.3/2/{second cut}}{
\begin{scope}[xshift=\dx cm]
\coordinate(i)at(0,1.38);\coordinate(j)at(1.85,1.38);\coordinate(k)at(1.85,0);\coordinate(l)at(0,0);
\draw[fog](i)--(j)--(k)--(l)--cycle;
\ifnum\id=0\draw[wire](i)--(k);\draw[other,preaction={draw=white,line width=4pt}](j)--(l);\fi
\ifnum\id=1 \draw[wire](i)--(.925,1.1)--(j);\draw[wire](k)--(.925,.28)--(l);\draw[other](.925,1.1)--(.925,.28)node[midway,right]{$a$};\fi
\ifnum\id=2 \draw[wire](i)--(.3,.69)--(l);\draw[wire](k)--(1.55,.69)--(j);\draw[other](.3,.69)--(1.55,.69)node[midway,above]{$b$};\fi
\foreach \p/\t/\pos in {i/i/left,j/j/right,k/k/right,l/\ell/left}\node[site,label={\pos:$\t$}]at(\p){};
\node[lab]at(.925,-.52){\labl};\end{scope}}
\node at(3.25,.69){$\simeq$};\node at(7.88,.69){$+$};
\end{tikzpicture}}
View an array as a matrix in the first cut, so $Y=I_N$. Partial transposition of the second register is the entry permutation
\[
     (T^\G)_{ij,k\ell}=T_{i\ell,kj}.
\]
It preserves trace and Frobenius norm, fixes $I_N$ and squares to the identity. Write $Q=B^\G$. Thus our rank constraints are $\rank P,\rank B\le R$. We allow real or complex entries. For $X=P+B^\G\ne0$ define
\[
  C=\frac{\N{P}+\N{B}}{\N{X}},\qquad
  \epsilon_X=\frac{\N{Y-X}}{\N{Y}} .
\]
We minimize the integer $R$ subject to $C\le K$ and $\epsilon_X\le\epsilon$. The budget concerns completed summands. Individual factors can be rescaled freely.
\topic{Lower bound for every budget}
For a rank-$R$ matrix, the absolute trace is at most the sum of singular values, hence at most $\sqrt R$ times its Frobenius norm. By invariance of trace,
\[
 \frac{|\langle Y,X\rangle|}{\N{Y}\N{X}}
 \le \frac{\sqrt R(\N{P}+\N{B})}{\sqrt N\,\N{X}}
 \le K\sqrt{R/N}.
\]
Projection onto the line through $X$ gives squared correlation at least $1-\epsilon^2$. For the exact identity trace argument see Schlesinger \refp{S}.

Zhu, Ren and Liu \refp{Z}, (6.3), give the same correlation bound with $r_J=R$ and $N_J=N$ on both cuts. For real entries with $d\ge2$ and $R=1$, Feng \refp{F}, Proposition A.1, gives the sharp squared correlation $4/d^2$ without a norm budget.
\foot{All logs have base two. We use the complex Frobenius inner product. Bulgaru \refp{B}, \S1, charges each summand the geometric mean of its two cut ranks.}

\pg{2}{A sum of commuting swaps}
At a single bit position let $F|x,y\rangle=|y,x\rangle$ for $x,y\in\{0,1\}$. On the second cut this four-by-four permutation has rank one. Indeed
\[
 F_{ij,k\ell}=\delta_{i\ell}\delta_{jk},
 \qquad (F^\G)_{ij,k\ell}=\delta_{ij}\delta_{k\ell}.
\]
For $c\in\bit^n$, let $F_c$ swap the two strings at positions with $c_j=1$. These symmetric permutations satisfy $F_cF_{c'}=F_{c+c'}$ modulo two. Each swapped pair contributes rank 1, each untouched pair rank 4. Thus
\[
       \rank(F_c^\G)=4^{n-\wt(c)},                         \tag{1}
\]
where $\wt$ counts ones.
\topic{Choose the swaps}
Labib \refp{La}, \S3.1, uses a random linear map to ensure minimum distance. We adapt the averaging argument of Labib and Russo \refp{LR}, p.~5, (4), to the weight $4^{-\wt(c)}$ in (1).

Fix $m\ge1$, $M=2^m$ with $M^2\le (8/5)^n$. There exists a linear map $G:\bit^m\to\bit^n$ for which
\[
 W(G)=\sum_{t\ne0}4^{-\wt(Gt)}
 \le (M-1)(5/8)^n<1/M .                                    \tag{2}
\]
With independent fair entries in $G$, each fixed $t\ne0$ gives independent fair bits in $Gt$. Each bit contributes a mean factor $(1+1/4)/2=5/8$. Sum over $t$ and choose $G$ at or below the mean. A nonzero kernel vector would contribute 1, so $G$ is injective.
\topic{Choose the signs}
Labib \refp{La}, Lemma~4, and Labib and Russo \refp{LR}, Lemma~5, use a signed partial-swap projector onto a smallest character space. Labib and Russo credit Jonas Helsen for the projector construction. For $h\in\bit^m$, let
\[
       B_h=\sum_{t\in\bit^m}(-1)^{h\cdot t}F_{Gt}.
\]
In $B_h^2$, each $u=t+t'$ occurs $M$ times and always has sign $(-1)^{h\cdot u}$. Thus $B_h^2=MB_h$, so $B_h/M$ is an orthogonal projector. Summing $B_h/M$ over $h$ gives $I_N$ because every $t\ne0$ cancels. Taking traces, a minimizing $h$ gives $b=\rank B_h\le N/M$.
\panel{\hf{The split.} Set $B=B_h$ and $P=I_N-B^\G$. The $t=0$ term cancels $I_N$, so (1) gives $\rank P\le NW(G)< N/M$ for every $h$, including the one minimizing $\rank B_h$.}
\foot{Linearity of expectation requires no independence between images of different messages.}
\pg{3}{How much cancels?}
To turn the rank estimate into a bound for a prescribed $K$, we compute the norms of both completed summands and then solve for $M$. We have $\Tr B=Mb$ and $\N B^2=M^2b$. Since $P=I_N-B^\G$ and $M\ge2$,
\[
  \N P^2=N+(M^2-2M)b\le (M-1)N,\qquad
  C\le \sqrt{M-1}+\sqrt M .
\]
Thus we divide the rank cap by $M$ while spending at most $2\sqrt M$ in cancellation. When $K\ge2$, take the largest power of two $M\le K^2/4$. Then $M>K^2/8$ and $M^2\le(8/5)^n$ in the theorem's range. If $M=1$ or $K<2$, simply use $P=I_N$ and $B=0$. This finishes the proof, including the integer-entry assertion for the summands. \hfill$\square$
\topic{A finite example}
For $n=4$, use the four masks below, taking a minus sign for each generator used. Write $S=F_{1100}$ and $T=F_{0011}$. Then $B=(I-S)(I-T)$.
\fig{\begin{tikzpicture}[x=.61cm,y=.69cm]
\foreach \x/\pat/\sign/\r in {0/0000/{+}/256,5.3/1100/{-}/16,10.6/0011/{-}/16,15.9/1111/{+}/1}{
\begin{scope}[shift={(\x,0)}]
\foreach \j in {1,...,4}{
\pgfmathtruncatemacro{\active}{mod(floor(\pat/10^(4-\j)),10)}
\ifnum\active=1
\draw[wire](\j-.32,1)--(\j+.32,0);\draw[other,preaction={draw=white,line width=3.5pt}](\j+.32,1)--(\j-.32,0);
\else\draw[wire](\j-.32,1)--(\j-.32,0);\draw[other](\j+.32,1)--(\j+.32,0);\fi}
\node at(2.5,1.64){$\sign\,\mathtt{\pat}$};
\node[lab]at(2.5,-.64){rank $\r$};\end{scope}}
\end{tikzpicture}}
\captn{Each pair of strokes is one bit position. Ranks are after partial transposition. The first tile cancels the identity, so only the last three contribute to $P$.}
Swapping two entire two-bit strings has a six-dimensional antisymmetric subspace. Consequently $B$ has rank $6^2=36$. The two rank-16 ranges of $S^\G,T^\G$ intersect in one dimension. The two operators commute and their nonzero eigenvalues are 4, so $P=S^\G+T^\G-S^\G T^\G$ has eigenvalue $-8$ there and 4 on the other 30 dimensions of the union's span. Thus $P$ has rank 31. This particular map satisfies $W=33/256<1/4$ directly, even though the sufficient random-map condition fails.
\topic{What the argument leaves undecided}
At $\kappa=\kc$ the rate is $2-2\kc\simeq1.661$. Above that budget the same construction still works. The resulting guarantee falls short of the unrestricted rate $\sqrt2$ from \refp{G} and \refp{A}. In particular the point where our averaging argument stops need not be a genuine change of slope.
\foot{Direct integer matrices of sizes 64 and 256 gave ranks $(1,28)$ and $(31,36)$ on the designated cuts. In the latter case the squared norms are 544 and 576. The examples illustrate the proof.}

\pg{4}{Weighted wires}
Let $A,B$ now denote two matrices of Frobenius norm one, possibly different and rectangular. Our target is $Y_{ijk\ell}=A_{ik}\overline{B_{j\ell}}$. Write $X=P+Q$ with the two rank constraints of \cf{1} and $C=(\N P+\N Q)/\N X$. Independent unitary changes on the four legs preserve both ranks, the norm and $C$. In singular coordinates,
\[
 Y_{ijk\ell}=\sqrt{p_i q_j}\,\delta_{ik}\delta_{j\ell},
\]
on the active indices, with zeros elsewhere. Here $p,q$ are squared singular values. Sample $I\sim p$ and $J\sim q$ independently, omitting zero weights, and put
\[
 U=-\log p_I,\qquad V=-\log q_J,\qquad L=U+V.
\]
The variables are the information in the sampled outcomes, in bits. A set of pairs has probability equal to the squared Frobenius norm of the corresponding part of $Y$.
\topic{A test using only light entries}
Let $w=\log R$. For any real threshold $t$, the part of $Y$ with $L>t$ is a weighted partial permutation on either cut. Its operator norm is at most $2^{-t/2}$. Pairing it with $P$ or $Q$ costs at most that number times the sum of the branch's singular values. Pair the rest of $Y$ with $X$ directly. For any nonzero proposal,
\[
  \frac{|\langle Y,X\rangle|}{\N X}
  \le\sqrt{\Pr[L\le t]}+C\,2^{(w-t)/2}.               \tag{3}
\]
Keeping the test array zero on unused indices avoids having to assume that projection preserves the cancellation ratio.
For instance, a proposal with error at most $\epsilon<1$ must have
\[
 C\ \ge\ 2^{(t-w)/2}
 \left(\sqrt{1-\epsilon^2}-\sqrt{\Pr[L\le t]}\right)_+ .
\]
At flat weights one recovers the first bound of the paper by approaching $\log N$ from below.
\topic{When cancellation grows subexponentially}
For integer $R\ge1$ and real $K\ge1$, let $e(R,K)$ be the infimum relative error with $C\le K$, allowing the zero output. Rescaling a nonzero proposal is free. Thus $1-e^2$ is the supremum of the squared left side of (3). Keep just the entries of mass at least $1/R$, at most $R$ of them, in $P$. Taking $t=w+2\log K+z$ in (3) gives, for $z>0$,
\[
 \Pr[L>t]-2^{1-z/2}-2^{-z}\ \le\ e(R,K)^2\ \le\ \Pr[L>w]. \tag{4}
\]
For $K=2^{o(n)}$ and $w/n\to r$, this determines the limiting squared error wherever the limiting distribution of $L/n$ is continuous at $r$. To see this, take $z=\sqrt n$ and squeeze between thresholds $r\pm\delta$ before sending $\delta$ to zero.
\foot{The head truncation may yield the zero array. For a nonzero head it has $C=1$. We make no claim that a change to singular coordinates or the subsequent contractions can be carried out efficiently.}

\pg{5}{The tradeoff for typical spectra}
Consider a sequence of pairs of matrices. Suppose $U/n\to h_A$ and $V/n\to h_B$ in probability, with finite nonnegative limits. For example, independent copies of fixed matrices give the Shannon entropies of the squared singular values by the weak law. Schmidt concentration is classical in quantum information \refp{E}.
\panel{\hf{Theorem 2.} For any $0<\epsilon<1$ and $K_n\ge1$ with $\log K_n/n\to\kappa$,
\[
 \lim_{n\to\infty}\frac{\log R_\epsilon(n,K_n)}{n}
 = h_A+h_B-2\kappa,\qquad
 0\le\kappa\le \kc\min(h_A,h_B).
\]
Here widths refer to the indicated weighted target. The limit is the same if the infimum error is used to define admissibility.}
\topic{Proof}
Below the stated rate, take $t$ just below $n(h_A+h_B)$ in (3), leaving a linear gap above $w+2\log K_n$. Both terms vanish. When $\kappa=0$, the matching upper bound follows directly from (4).
For $\kappa>0$, fix $0<\kappa'<\kappa$ and then $\eta>0$ small enough that $\kappa'+3\eta<\kappa$. On each wire keep only values within $\eta$ of the limiting information per site. Their joint mass tends to one. On the first wire each retained probability lies between $2^{-n(h_A+\eta)}$ and $2^{-n(h_A-\eta)}$. The second has the analogous bounds.
\topic{Pad, split and rescale}
Pad to dimensions $2^a,2^b$ for $a=\lceil n(h_A+\eta)\rceil$, $b=\lceil n(h_B+\eta)\rceil$. Pair $\min(a,b)$ bits. Apply the main theorem with budget $2^{n\kappa'}$ on those pairs. On the remaining $|a-b|$ bits use one unchanged identity wire in both summands. This multiplies each rank by $2^{|a-b|}$ and preserves the norm ratio. Thus the width is at most $8\,2^{a+b-2n\kappa'}$.
Multiply the first two legs by the retained square-root weights, extended by zeros, and discard padding on every leg. Ranks cannot increase. Before scaling the sum of norms is at most $2^{n\kappa'+(a+b)/2}$. Scaling reduces it by a factor at most $2^{-n(h_A+h_B-2\eta)/2}$. The output norm tends to one, so $C\le 2^{n(\kappa'+2\eta)+O(1)}\le K_n$ eventually. The omitted mass tends to zero. Let $\eta\downarrow0$ and $\kappa'\uparrow\kappa$. \hfill$\square$
\topic{Why the concentration assumption matters}
Give one value probability $1/2$ and each of $2^n$ other values probability $2^{-n-1}$ on each wire. The mean information per site tends to $1/2$ on each side, but $L/n$ tends in law to $0,1,2$ with masses $1/4,1/2,1/4$. With $K=1$ and rate $1.5$, (4) gives limiting squared error $1/4$. Plugging the means into Theorem 2 would incorrectly predict vanishing error.
\foot{The slack before scaling matters. Multiplying by positive diagonal matrices preserves rank on the active space but can magnify the ratio between branch norms and output norm.}

\pg{6}{The unrestricted geometric bound}
Here and in the unrestricted parts below, assume the statements of \refp{G} and \refp{A} cited explicitly. For ranks of $A,B$ at most $2^{Mn}$ with $M$ fixed, put $D=\sqrt{U^2+V^2}$, $R=\lfloor2^{nr}\rfloor$, $r\ge0$. For every fixed $\delta>0$ we claim
\[
 \Pr[D>n(r+\delta)]-o(1)\le e(R,\infty)^2
 \le\Pr[D>n(r-\delta)]+o(1).                              \tag{5}
\]
In particular the unrestricted width exponent under concentration is $\sqrt{h_A^2+h_B^2}$ at fixed error in $(0,1)$.
\topic{Flat correlation estimate}
Take two identity wires with log sizes $a,b$. Write $s=a+b$, $d_*=\sqrt{a^2+b^2}$ and $w=\log R<d_*$. Place the terminals $i,j,k,\ell$ at $x,y,-x,-y$ for orthonormal planar $x,y$. The target price is $2s$, and the output half-perimeter is $\Delta=2\sqrt2$. Join the two sites on each side of the first cut to hubs at $\pm tz$, where $z=(ax+by)/d_*$. The hub factorization of \refp{G}, \S4.2, bounds every ordinary planar price by
\[
 2a\|x-tz\|+2b\|y-tz\|+2tw
 \le 2s-2t(d_*-w)+st^2.
\]
Use concavity of square root and take $t=(d_*-w)/s$. Replace $y$ by $-y$ in the hub choice for the second term. By \refp{G}, (2.3) and Theorem 5.3, addition costs at most $\Delta$ above the larger bound. By \refp{A}, Theorems 5.8 and 8.3, the supremum plus $\Delta\log(\gamma^{-2})$ is at least $2s$ for nonzero absolute cosine $\gamma$ with the target. Therefore
\[
                 \gamma^2\le 2\cdot 2^{-(d_*-w)^2/(2\sqrt2\,s)} .          \tag{6}
\]
For one trivial alphabet use ordinary rank at most $2R$ and $\gamma^2\le 2R/2^s$ instead.
\topic{Transfer to unequal weights}
Bin $U,V$ in intervals $[u,u+1)$ with integer endpoints. Restrict $i,k$ to one bin and $j,\ell$ to another. On such a block move the two weight factors from the target to the proposal in the inner product. Ranks are preserved and the ratio of extreme diagonal factors is at most two. If $F$ scales the first two legs and $Y_0$ is the flat block, then
\[
 \frac{|\langle FY_0,X\rangle|}{\N{FY_0}\N X}
 =\frac{|\langle Y_0,FX\rangle|}{\N{Y_0}\N{FX}}\,
   \frac{\N{Y_0}\N{FX}}{\N{FY_0}\N X}.
\]
The last fraction is at most two, so the weighted cosine is at most twice the flat bound. Zero proposals have the full block error directly.
\foot{The same placement is used for both terms. Only the contracted hubs move. This uniformity permits the supremum in the correlation theorem.}

\pg{7}{Error profiles and physical outputs}
For the lower bound in (5), drop bins beyond $(M+1)n$ and bins of mass below $2^{-\eta n}$. This costs $o(1)$ probability by the rank bound and the remaining $O(n)$ bins. A retained bin starting at $u$ has log count between $u-\eta n$ and $u+1$. For sufficiently small $\eta$ each block meeting $D>n(r+\delta)$ has flat radius at least $nr+\delta n/2$. By (6) its squared error is at least its mass times $1-o(1)$, uniformly, even after optimal rescaling. Sum over disjoint blocks.
For the upper bound retain blocks meeting $D\le n(r-\delta)$. If $r<\delta$ use zero. Otherwise round the log counts divided by $n$ strictly upward to a finite positive mesh of radius at most $r-\delta/2$, leaving coordinate slack, for instance one extra step of size $\delta/16$. On each mesh point \refp{G}, Theorem 4.1 at zero shift, gives an exact split with log widths at most $n(r-\delta/2)+o(n)$. Restrict the alphabets, restore weights and pad by zeros. Concatenating the $O(n^2)$ lists fits by slack. Only omitted mass contributes error.
\topic{Pure targets in trace distance}
Set $A=B$ and view $Y=|\psi\rangle\langle\psi|$ as a matrix on $ik\mid j\ell$. Require $X$ to be a density matrix on this cut. With only this constraint, for each of the optimal squared trace distance and optimal infidelity, (5) holds with $D$ replaced by $\sqrt2\,U$. If each summand is positive semidefinite, replace $D$ by $2U$, without any geometric input. Trace distance is $\|X-Y\|_1/2$ and infidelity is $1-\langle\psi|X|\psi\rangle$.
Write $c=\sqrt2$ or $2$ respectively. Split the Schmidt vector at $u=n(r+\delta)/c$ and call its unnormalized tail $v$, of squared norm $q$. Then $\alpha=\langle v|X|v\rangle=o(1)$. For positive terms the two branch norms sum to at most their total trace, giving $\alpha\le 2^{-u}\sqrt R$. Otherwise apply the block argument above to $vv^\dagger$ using original masses. Both log counts are at least $u-1-\eta n$ after discarding. The overlaps sum to $o(1)$ by Cauchy--Schwarz on blocks and $\N X\le1$.
\topic{One draw or two?}
The tail projector tests pairs on which \emph{both} Schmidt weights are small. Positivity of the physical output then controls coherence between the head and the tail. That is why a single draw from the Schmidt spectrum determines the physical error profile. A Frobenius test on a general array can count a heavy and a light entry together and needs the full two-draw distribution.
\foot{The two ranks are operator Schmidt rank of the first term and rank after partial transposition of the second. Positivity always refers to the physical matrix before those rearrangements.}
\pg{8}{Testing the missing Schmidt weight}
Positivity of the total output gives $\langle\psi|X|\psi\rangle\le(\sqrt{1-q}+\sqrt\alpha)^2$. To recover the sharp square root for trace distance, suppose first $0<q<1$. Let $h,t$ be the normalized head and tail. On their span,
\[
 Y-|h\rangle\langle h|=
 \begin{pmatrix}-q&\sqrt{q(1-q)}\\ \sqrt{q(1-q)}&q\end{pmatrix}.
\]
The eigenvalues are $\pm\sqrt q$. In the positive eigenvector $z$, test $Y-X$ with the projector $|z\rangle\langle z|$. The expectation is bounded by the sum of the positive eigenvalues of $Y-X$, which equals trace distance since $\Tr(Y-X)=0$. Now $\langle h|X|h\rangle\le1$, $\langle t|X|t\rangle=\alpha/q$ and the absolute off-diagonal entry is at most $\sqrt{\alpha/q}$. Thus
\[
 \tfrac12\|Y-X\|_1\ge\sqrt q-2\sqrt{\alpha/q}-\alpha/q .
\]
This yields the lower bound for squared distance when $q$ stays positive. For $q\to0$ it is automatic, and for $q=1$ test with $Y$ itself. These cases suffice by subsequences.
\topic{Matching upper bound}
Instead keep the head at $u=n(r-\delta)/c$. Its normalized pure projector has infidelity and squared trace distance equal to the omitted mass. If the head is empty use a product state. Otherwise its Schmidt count is at most $2^u$. For positive terms the projector alone has first-cut rank at most $2^{2u}$. For general terms use \refp{G}, Theorem 4.1 at zero shift, with both log sizes $n(r-\delta/2)/\sqrt2+o(n)$, restricting to the retained Schmidt coordinates and scaling. At $r=\delta$ a single coordinate suffices. The sum is an exact projector.
\topic{Finite cancellation budgets}
If $U/n\to s$ in probability, $K_n\ge1$ and $\log K_n/n\to\kappa\in[0,\kc s]$, the exponent with a physical output is $2s-2\kappa$ at any fixed trace distance or infidelity tolerance in $(0,1)$. Indeed $\alpha\le 2^{-u}\sqrt R\, K_n$ by $\N X\le1$. For rates below $2s-2\kappa$ take $u$ slightly below $ns$ to force $q\to1$ and $\alpha\to0$. For $\kappa>0$ use identical typical sets in \cf{5} and divide both terms by the trace of their sum, leaving $C$ unchanged. For $\kappa=0$ keep $U\le n(s+\eta)$. The normalized head projector alone has $C=1$, width at most $2^{2n(s+\eta)}$ and vanishing error. Let $\eta\downarrow0$.
\foot{For a maximally entangled vector with $d$ weights, positive branches have squared fidelity at most $\sqrt R/d$ by the same tail test on the entire vector. For $R=m^2$ with $m\le d$, truncation to $m$ coordinates attains it.}

\pg{9}{A reversal on a chain of squares}
Take $n$ Ising squares $a_t,b_t,c_t,d_t$ in cyclic order. Join $a_t$ to $a_{t+1}$ with open ends. All bonds have magnitude $|J|$. Compare positive signs with independent fair signs. Gauge the bridges and first three edges of each square positive by flipping spins along the resulting spanning tree. The only remaining signs $z_t$ on $d_ta_t$ are the cycle products, independent fair signs in the random case. Spin flips merely permute rows or columns of the spatial matrix.
\fig{\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \i in {0,1,2}{
\begin{scope}[shift={(\i*3.2,0)}]
\draw[wire](0,1.3)--(1.55,1.3)--(1.55,0)--(0,0);
\draw[other](0,0)--(0,1.3)node[pos=.72,left]{$z_{\the\numexpr\i+1}$};
\foreach \x/\y/\n/\pos in {0/1.3/a/above,1.55/1.3/b/above,1.55/0/c/below,0/0/d/below}
\node[site,label={\pos:$\n$}] at(\x,\y){};
\ifnum\i<2\draw[wire](0,1.3)to[out=62,in=118](3.2,1.3);\fi
\end{scope}}
\draw[dashed,grey](-.9,.65)--(8.5,.65)node[lab,right]{cut};
\end{tikzpicture}}
Use the square root of each normalized Gibbs probability as a vector amplitude. Make a matrix $A_n$ with all $a,b$ spins on the row side and $c,d$ on the column side. For $K=\beta|J|>0$ (now temperature notation), set $x=e^{2K}$ and $E_z=ab+bc+cd+zda$. Up to normalization the amplitude is
\[
  \exp\left[\tfrac K2\left(\sum_t E_{z_t}(a_t,b_t,c_t,d_t)
                  +\sum_{t<n}a_ta_{t+1}\right)\right].
\]
Its rank is always $4^n$. The $2n$ crossing bonds are invertible two-by-two kernels and within-side weights are invertible diagonal factors.
\topic{Four-dimensional output matrices}
For fixed $a$ define $(M_{z,a})_{b,cd}=\exp(KE_z/2)$ and $B_z^a=M_{z,a}^T M_{z,a}/\N{M_{z,a}}^2$. The denominator is independent of $a$ by global spin flip. Summing out each $b$ and then the bridges gives exactly
\[
 \rho_n=A_n^\dagger A_n=\E_a\big[B_{z_1}^{a_1}\otimes\cdots\otimes B_{z_n}^{a_n}\big].
\]
On each interval keep its signs fixed. The spin $a$ starts uniformly and flips with probability $p=1/(1+x)$ per bridge. Given $a$, the outputs are independent.
\topic{What information is left after the sum?}
Given a backbone spin, $B_z^a$ is the density matrix on the two right spins after the other left spin has been discarded. Successive right outputs are correlated only through the classical path. This lets us charge at most one bit of mutual information at a block boundary.
\foot{The cut is longitudinal. Transfer along the chain takes constant width. Compare the boundary partial sum of Sasagawa and coauthors \refp{I}. This graph does not model a bulk glass transition.}

\pg{10}{Entropy and typicality at fixed signs}
Let $S$ be von Neumann entropy in bits, $f_m=\E_z S(\rho_m)$ and $s=\lim f_n/n$. Two adjacent blocks are independent conditional on the last backbone spin of the first. Their mutual information is thus at most one bit, by strong subadditivity \refp{L} after adjoining that bit and the entropy bound for a mixture. Therefore $f_j+f_m-1\le f_{j+m}\le f_j+f_m$. Subadditivity gives the limit, and $(f_m-1)/m\le s\le f_m/m$ gives continuity uniformly by finite blocks. At fixed signs the same cost of one bit per join applies. The strong law on disjoint sign blocks, first at each fixed $m$ and then with $m\to\infty$, gives $S(\rho_n)/n\to s$ almost surely.
\topic{Concentration of the sampled eigenvalue}
Fix a typical sign sequence and block size $m$. Let $\tau$ be the product of the actual block marginals including the last partial block. Restarting the fair backbone at each join changes each path weight by a ratio at most two in the direction original over restarted. Each original transition probability is at most twice its restarted value $1/2$. Positivity of every conditional product therefore gives $\rho_n\le 2^{\lfloor n/m\rfloor}\tau$.
Measure $\rho_n$ in a product of block eigenbases of $\tau$. The negative log of the observed $\tau$ eigenvalue is a sum of bounded block variables for fixed $m,K$ by full rank and finitely many sign patterns. Its mean per square tends to $f_m/m$. Its variance is $O_{m,K}(n)$. Conditional on the backbone the block outcomes are independent. The covariance of conditional means $h$ blocks apart is bounded by a constant times $|1-2p|^{(h-1)m}$ from the two-state transition matrix.
Choose $1/m<\eta$. Chebyshev puts all but $o(1)$ of the mass in the spectral projection $P$ of $\tau$ for information per square in $[s-\eta,s+2\eta]$. Then
\[
  \rank P\le2^{n(s+2\eta)},\qquad P\rho_nP\le2^{-n(s-2\eta)}P.
\]
Eigenvalues of $\rho_n$ below $2^{-n(s+3\eta)}$ have total mass at most $2^{-n\eta}+o(1)$ by splitting their contribution against $P,I-P$. The projection $Q$ above $2^{-n(s-3\eta)}$ has rank at most $2^{n(s-3\eta)}$. Insert $P+(I-P)$ in $Q\sqrt{\rho_n}$, bounding the first term by $\sqrt{\rank Q}$ times its operator norm and the other by the discarded mass's square root. Thus $\N{Q\sqrt{\rho_n}}\le2^{-n\eta/2}+o(1)$. Both tails vanish. For each fixed finite temperature this proves $U/n\to s$ in probability under the squared Schmidt weights, almost surely in disorder. Averaging $\rho_n$ over the signs before taking its spectrum would answer a different question.
\foot{No common eigenbasis of $\rho_n$ and $\tau$ is assumed. For general stationary ergodic quantum typicality see \refp{T}. Here we need the conclusion for a fixed, generally nonstationary sample.}
\pg{11}{Two temperatures, opposite orderings}
Put $\bar B_z=(B_z^++B_z^-)/2$ and let $h_2$ denote binary entropy. We obtain
\[
 \E_z S((1-p)B_z^++p B_z^-)\le s
 \le\min\big\{\E_z S(\bar B_z),\,\E_z S(B_z^+)+h_2(p)\big\}.           \tag{7}
\]
For the lower bound expand entropy by the chain rule. Condition each right output on the preceding classical spin as well as the previous outputs, which can only lower conditional entropy by \refp{L}. The previous outputs then give no further information. Either preceding spin gives the same entropy by spin flip. Introduce a stationary predecessor for the first site. The first upper bound is subadditivity. The second pays the entropy $1+(n-1)h_2(p)$ of the whole classical path plus mean conditional entropy. Indeed refine each mixture component into eigenvectors. The Gram matrix of these weighted vectors has the output's nonzero spectrum and the refined probabilities on its diagonal. Dephasing cannot decrease entropy by concavity.
\fig{\begin{tabular}{@{}lcc@{}}
\toprule
$x=e^{2K}$ & Positive signs & Independent fair signs\\\midrule
$5/3$ & $[0.2334115,0.2401392]$ & $[0.2257533,0.2320000]$\\
$16$  & $[0.3591531,0.3802330]$ & $[0.5354130,0.6233910]$\\\bottomrule
\end{tabular}}
\captn{Outward bounds in bits per square. Take the minimum only after averaging over signs. At $5/3$ the random value is lower by more than 0.0014. At 16 it is higher by more than 0.15.}
\topic{Reproducing the enclosures}
Scale each local amplitude to $x^{(E_z-\min E_z)/4}$. For each sign the energies differ by multiples of four, so the matrices in (7) are rational. Isolate characteristic roots, with multiplicity, in rational intervals of width at most $10^{-13}$. Ignore exact zeros. For $0<l\le\lambda\le u\le1$ bound $-\lambda\log\lambda$ between $-l\log u$ and $-u\log l$. Reduce logarithms by powers of two to $\ln y$, $1\le y\le2$, and divide by the enclosure of $\ln2$. Write $v=(y-1)/(y+1)$. After summing $2v^{2j+1}/(2j+1)$ for $0\le j<16$, the remaining positive tail is at most $2v^{33}/(33(1-v^2))$.
For the doubled amplitude, the exponents at fixed error in $(0,1)$ are $2s$ with subexponential cancellation and $\sqrt2s$ without the budget, the latter conditional on \refp{G} and \refp{A}. Both orderings reverse. By continuity there is at least one zero of the entropy difference between the two temperatures. The same reversal holds at trace distance tolerance in $(0,1)$ for positive versus unrestricted branches.
\foot{In the cold limit (7) squeezes $s$ to the mean entropy at fixed attachment spin. A clean square freezes. A frustrated square retains weights $(2\pm\sqrt2)/4$, from two rows of squared norms 3 and 1 with overlap 1 before normalization.}

\pg{12}{Sources and remaining question}
\topic{How far does the linear tradeoff extend?}
For flat wires, assuming \refp{G} and \refp{A}, the geometric and trace converses together require a rate at least $\max(\sqrt2,2-2\kappa)$. The swap construction attains this bound up to $\kc$. Beyond $\kc$ we have an upper bound of $2-2\kc$ by reusing the same construction. Determining the rate there requires more. Integer coefficients alone give no useful control of branch Frobenius norms.
\fig{\begin{tikzpicture}[x=22cm,y=4.4cm]
\fill[light] (.169518,1.660964)--(.40,1.660964)--(.40,1.414214)--(.292893,1.414214)--cycle;
\draw[grey,->](0,1.35)--(.425,1.35)node[right]{$\kappa$};
\draw[grey,->](0,1.35)--(0,2.065)node[left]{$r$};
\draw[dashed,grey](.169518,1.35)--(.169518,1.660964)--(0,1.660964);
\draw[dashed,grey](.292893,1.35)--(.292893,1.414214)--(0,1.414214);
\draw[wire](0,2)--(.169518,1.660964);
\draw[teal,thick,dashed](.169518,1.660964)--(.4,1.660964);
\draw[other](.169518,1.660964)--(.292893,1.414214)--(.4,1.414214);
\node[lab]at(.307,1.532){gap};
\node[lab]at(.141,1.895){proved};
\node[left]at(0,2){$2$};
\node[left]at(0,1.660964){\small $1.661$};
\node[left]at(0,1.414214){$\sqrt2$};
\foreach \x/\t in {0/0,.169518/{0.170},.292893/{0.293},.4/{0.4}}\node[below]at(\x,1.35){\small$\t$};
\end{tikzpicture}}
\captn{The solid green segment gives the exact rate in the main theorem. The dashed line above the shaded region is achievable. The orange lower bound uses the geometric result for its horizontal portion.}
\begingroup\fontsize{9.1}{10.9}\selectfont\setlength{\parskip}{2.5pt}\raggedright
\newcommand{\itemref}[2]{\par\noindent\hangindent=23pt\makebox[23pt][l]{\hypertarget{bib-#1}{\hf{[#1]}}}#2\par}
\def\baseurl{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints}
\itemref{La}{Farrokh Labib. \href{https://hexagonmath.org/2612.01650v1}{Exponential lower bounds on approximate stabilizer rank from planar tensor stability}. Hexagon 2612.01650v1, 2026, \S3.1, Lemma~4.}
\itemref{LR}{Farrokh Labib and Vincent Russo. \href{https://arxiv.org/abs/2612.22763v1}{Exponential lower bounds on approximate stabilizer rank from planar tensor stability}. arXiv:2612.22763v1, 2026, Lemma~5 and (4).}
\itemref{Z}{Zetong Zhu, Jiankang Ren and Qianli Liu. \href{https://arxiv.org/abs/2612.31998v1}{Sharp two-cut trade-offs and three-cut separations for restricted partition rank}. arXiv:2612.31998v1, 2026, (6.3).}
\itemref{S}{Samuel Schlesinger. \href{https://github.com/cslib-community/cslib-frontier/blob/f94cbdcf742ad773666384ac98f30f0ee19763e7/CslibFrontier/Foundations/LinearAlgebra/Matrix/PartialTransposeCrossing/SchattenBounds.lean\#L417-L420}{Frobenius and Schatten-$\infty$ crossing lower bounds and projector saturation}. CslibFrontier, 2026. See \cf{1}.}
\itemref{G}{OpenAI. \href{\baseurl/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf}{Euclidean geometry in the asymptotic spectrum of tensors}. 24 November 2026. Equation (2.3), Theorem 4.1, \S4.2 and Theorem 5.3.}
\itemref{A}{OpenAI. \href{\baseurl/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}{Arithmetic tensor geometry}. 11 December 2026 edition. Theorems 5.8 and 8.3. We use the ordinary correlation inequality, with no modular approximation.}
\itemref{F}{Pengbin Feng. \href{https://arxiv.org/abs/2612.21913v1}{Arithmetic tensor geometry and the cost of sharing information}. arXiv:2612.21913v1, 2026, \S14 and Proposition~A.1.}
\itemref{B}{Cristian Bulgaru. \href{https://hexagonmath.org/2612.00814v3}{Rank costs of the tensor swap and its secant loci}, 2026, \S1. See \cf{1}.}
\itemref{E}{C.\ H.\ Bennett, H.\ J.\ Bernstein, S.\ Popescu and B.\ Schumacher. \href{https://doi.org/10.1103/PhysRevA.53.2046}{Concentrating partial entanglement by local operations}, 1996.}
\itemref{L}{E.\ H.\ Lieb and M.\ B.\ Ruskai. \href{https://www.numdam.org/item/RCP25_1973__19__A5_0.pdf\#page=4}{Proof of the strong subadditivity of quantum-mechanical entropy}, 1973, Theorem 2(i).}
\itemref{I}{Y.\ Sasagawa, H.\ Ueda, J.\ Genzor, A.\ Gendiar and T.\ Nishino. \href{https://arxiv.org/abs/1708.03463v3}{Entanglement entropy on the boundary of the square-lattice $\pm J$ Ising model}, version 3.}
\itemref{T}{I.\ Bjelakovi\'c, T.\ Kr\"uger, R.\ Siegmund-Schultze and A.\ Szko\l a. \href{https://doi.org/10.1007/s00222-003-0318-3}{The Shannon--McMillan theorem for ergodic quantum lattice systems}, 2004, Theorem 2.1.}
\endgroup
\end{document}